\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.36in,textheight=9.13in,centering]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\definecolor{move}{HTML}{256665}
\definecolor{support}{HTML}{81492F}
\tikzset{vertex/.style={circle,fill=black,inner sep=1.25pt},
         newedge/.style={draw=move,line width=1.1pt},
         guide/.style={draw=black!40,densely dotted,thin}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\pos}[1]{\langle #1\rangle}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\relint}{\operatorname{relint}}
\hypersetup{pdfauthor={Scott Duke Kominers},pdftitle={Making piecewise linear maps simplicial via stellar subdivision}}

\begin{document}
\title[Making PL maps simplicial via stellar subdivision]{Making piecewise linear maps simplicial\\via stellar subdivision}
\author{Scott Duke Kominers}
\address{Harvard Business School; Department of Economics and Center of Mathematical Sciences and Applications, Harvard University; and a16z Frontier Research}
\email{kominers@fas.harvard.edu}
\begin{abstract}
We show that every piecewise linear map between finite geometric simplicial complexes becomes simplicial after iterated stellar subdivisions of its source and target. Applying this result to the identity map gives an alternative proof of Adiprasito and Pak's theorem that any two finite geometric triangulations of the same polyhedron admit a common stellar refinement.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}

A longstanding question in \emph{piecewise linear} (PL) topology was whether two finite simplicial complexes with PL homeomorphic realizations always admit combinatorially isomorphic iterated stellar subdivisions. Adiprasito and Pak \cite[Remark~1.5]{AP} trace this question, often called \emph{Alexander's conjecture}, to Tietze's $1908$ formulation of the \emph{Hauptvermutung}, which asked for a common subdivision of homeomorphic complexes by elementary subdivisions \cite[p.~12]{Tietze}. In $1930$ Alexander proved that stellar subdivisions and their inverses connect any two PL-homeomorphic finite simplicial complexes \cite{Alexander}. The conjecture asked whether all subdivisions could precede all inverse moves.

Hudson posed the geometric version for two triangulations of the same polyhedron \cite[Chapter~I, p.~14]{Hudson}. Adiprasito and Pak proved that any two such finite triangulations $A$ and $B$ have a \emph{common stellar refinement}, i.e., a single triangulation obtainable from each by a finite sequence of stellar subdivisions \cite[Theorem~1.1]{AP}. The existence of a common stellar refinement implies Alexander's conjecture \cite[Theorem~1.4]{AP} and, over $\mathbb Q$, the weighted form of Oda's strong factorization conjecture \cite[discussion following Theorem~1.1 and \S8.1]{AP}.

Adiprasito and Pak use stellar subdivisions to reduce to the case in which $B$ refines $A$ \cite[Lemma~2.1]{AP}. They subdivide $A$ at an arbitrarily chosen interior point of each maximal simplex. Within that simplex, they refine $B$ until radial projection from the chosen point carries each simplex disjoint from it onto a simplex of the boundary triangulation \cite[Proposition~5.1]{AP}. Once the two boundary triangulations agree by induction on dimension, an ordering of the vertices of the refined $B$ determines stellar subdivisions of $A$ that make the two triangulations agree throughout the simplex \cite[Proposition~4.2 and \S6]{AP}.

Making the two triangulations agree is equivalent to making the identity map between them simplicial. Here we prove directly, and more generally, that any prescribed PL map can be made simplicial by stellar subdivisions of its source and target. We pass from simplices to cones and induct on the largest dimension of a target cone. Even when the prescribed map is the identity, the inductive step calls for a linear projection that collapses an interior ray to the origin. Because the inductive hypothesis covers arbitrary PL maps into lower-dimensional targets, it applies to this projection and yields the radial projection property used by Adiprasito and Pak.

Write $|X|$ for the \emph{underlying polyhedron} of a finite geometric simplicial complex $X$. A \emph{PL map} is a continuous map that is affine on each cell of a finite polyhedral subdivision of its domain. A map $f\colon |X|\to |Y|$ is \emph{simplicial} on $X$ and $Y$ if its restriction to each simplex of $X$ is affine and maps the vertices to vertices of a single simplex of $Y$, possibly with repetitions. The \emph{cone from a point $p$ over a face $H$} is their convex hull. A \emph{stellar subdivision} at $p\in |X|$ replaces each simplex containing $p$ by the cones from $p$ over its codimension-$1$ faces that omit $p$, together with their faces. At a vertex the subdivision is trivial. A finite sequence of stellar subdivisions gives a \emph{stellar refinement}. For a subfield $k\subseteq\R$, a polyhedral complex is \emph{defined over $k$} if all its vertices have coordinates in $k$. A PL map is defined over $k$ if on some subdivision defined over $k$ its affine formulas have coefficients in $k$.

\begin{theorem}\label{thm:pl}
Let $X,Y$ be finite geometric simplicial complexes and $f\colon |X|\to |Y|$ a PL map. There are stellar refinements $X'$ of $X$ and $Y'$ of $Y$ for which $f\colon X'\to Y'$ is simplicial. If $X,Y$ and $f$ are defined over a subfield $k\subseteq\R$, the subdivision centers may be chosen with coordinates in $k$.
\end{theorem}

Taking $f$ to be the identity in Theorem~\ref{thm:pl} recovers the common stellar refinement theorem of Adiprasito and Pak \cite[Theorem~1.1]{AP}.

\begin{corollary}\label{cor:ap}
Two finite geometric triangulations of the same polyhedron have a common stellar refinement. If both triangulations are defined over a subfield $k\subseteq\R$, the common refinement can be chosen over $k$.
\end{corollary}
\begin{proof}
Let $X$ and $Y$ be the two triangulations. Apply Theorem~\ref{thm:pl} to the identity $|X|\to |Y|$, and let $X'$ and $Y'$ be the resulting stellar refinements. Each simplex of $X'$ is then the convex hull of vertices of a simplex of $Y'$, hence a face of that simplex. Thus $X'$ is a subcomplex of $Y'$. Their supports coincide, so $X'=Y'$.
\end{proof}

\subsection*{Comparison with earlier results}
The common stellar refinement theorem of Adiprasito and Pak (Corollary~\ref{cor:ap} above) already gives the conclusion of Theorem~\ref{thm:pl} when the prescribed map $f$ is a PL homeomorphism: The affine form of Lemma~\ref{lem:cut} gives a stellar refinement of the source on whose simplices $f$ is affine. The images of the resulting simplices triangulate the target because $f$ is a homeomorphism. Take a common stellar refinement of this image triangulation and $Y$, and transport the subdivisions of the image triangulation back to the source by $f^{-1}$. The refined map is a simplicial isomorphism. Applied to a PL homeomorphism between the realizations of two abstract complexes, this gives the isomorphic stellar refinements in Alexander's conjecture. Adiprasito and Pak \cite[\S7]{AP} give this argument and credit the implication to Anderson and Mn\"ev \cite{AndersonMnev}.

Theorem~\ref{thm:pl} allows $f$ to be an arbitrary PL map. Such a map may collapse a simplex or identify points in the interiors of distinct simplices, so in general there is no inverse by which to transport the subdivisions. Hudson obtains a stellar refinement of the target that makes $f$ simplicial after a suitable subdivision of the source \cite[Chapter~I, Lemma~1.10]{Hudson}. He constructs the source subdivision by intersecting source simplices with preimages of target simplices and triangulating the resulting cells \cite[Chapter~I, Lemmas~1.8--1.9]{Hudson}. Theorem~\ref{thm:pl} shows that the source subdivision can also be obtained by a sequence of stellar subdivisions.

\subsection*{Outline of the proof}
Section~\ref{sec:reduction} deduces Theorem~\ref{thm:pl} from its analogue for fans (Theorem~\ref{thm:fan}) by taking sections of cones at height $1$. The proof of the fan theorem proceeds by induction on the target dimension. To see the geometric idea behind the induction, consider one source simplex $\Delta$ on which $f$ is affine. Suppose its image $Q=f(\Delta)$ is a union of target simplices and a triangulation of the source boundary $\partial\Delta$ already maps simplicially. Choose an interior point $q$ of $\Delta$. We \emph{cone the boundary triangulation from $q$}, that is, we take the convex hull of $q$ with each boundary simplex, together with all faces of these hulls. This triangulates $\Delta$, but an edge from $q$ to a boundary vertex $x$ may map across several target simplices. Write $b=f(q)$ and $w=f(x)$. If a target vertex $u$ lies strictly between $b$ and $w$, there is a unique point $z$ of $qx$ with $f(z)=u$. Figure~\ref{fig:edge} shows how subdividing at $z$ makes $f$ simplicial on one of the two resulting triangles.

To find such pairs, put $m=\dim Q$ and consider \emph{radial projection} from $b$, which lies in the relative interior of $Q$. It sends each point of $Q\setminus\{b\}$ to the point of $\partial Q$ in the same direction from $b$. Place $Q$ at height $1$ and take its cone $F$ from the origin. This target cone now serves as the source of a new map $\pi$, the linear projection along the line through the origin and $(b,1)$. The cone $F$ has dimension $m+1$, and the quotient of its span by this line has dimension $m$. The inductive hypothesis therefore applies to $\pi$. Two points of $Q\setminus\{b\}$ have the same radial image precisely when the images of their height-$1$ lifts under $\pi$ lie on the same ray in the quotient. Lemma~\ref{lem:pair} uses this correspondence to show that, after the resulting stellar refinement, radial projection takes the vertices of each simplex disjoint from $b$ to vertices of a single boundary simplex. For an $m$-simplex, its $m+1$ vertices thus have at most $m$ distinct images. Two lie on the same ray from $b$. Taking the nearer vertex as $u$ and the farther as $w$ gives the desired pair.

The pair obtained in the way just described depends on the target simplex. To subdivide a source edge $qx$ with $f(x)=w$, we need a choice of $u$ that works in \textit{every} simplex incident to $qx$. The target subdivisions lift over the part of the source where $f$ is already simplicial, including $\partial\Delta$ (Lemma~\ref{lem:lift}). Each center used in a lift maps to the target vertex just inserted. We now fix the target triangulation. Its maximal simplices can be taken to be exactly the maximal domains of affinity of a convex piecewise affine function on $Q$. Lemma~\ref{lem:regular} gives this property before the projection step and shows that subsequent stellar subdivisions preserve it. Such a function orders the choices of $w$ so that the same $u$ belongs to every remaining maximal target simplex containing $w$ (Lemma~\ref{lem:radial}). We subdivide the corresponding source edges at the preimages of $u$ and omit those target simplices from consideration at later steps. They remain in the target triangulation. Thus no interior subdivision of $\Delta$ requires a further target subdivision. Repeating the construction in order of increasing source dimension extends simpliciality to the entire source.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.25cm,y=1.1cm,font=\small,line join=round,line cap=round]
\begin{scope}
\coordinate (q) at (0,0); \coordinate (z) at (1.60,0);
\coordinate (x) at (3.05,0); \coordinate (y) at (.93,1.48);
\fill[move!13] (z)--(x)--(y)--cycle;
\draw (q)--(x)--(y)--cycle;
\draw[newedge] (z)--(y);
\foreach \p/\lab/\place in {q/q/below,z/z/below,x/x/below,y/y/above}
  \node[vertex,label={\place:$\lab$}] at (\p) {};
\end{scope}
\node[font=\small] at (1.52,-.77) {Source};
\draw[->,semithick] (3.35,.60)--node[above]{$f$}(4.28,.60);
\begin{scope}[xshift=5.81cm]
\coordinate (b) at (0,0); \coordinate (t) at (.76,0);
\coordinate (u) at (1.60,0); \coordinate (w) at (3.05,0);
\coordinate (v) at (1.35,1.48);
\fill[move!13] (u)--(w)--(v)--cycle;
\draw (b)--(w)--(v)--cycle;
\draw (t)--(v); \draw[newedge] (u)--(v);
\foreach \p/\lab/\place in {b/{f(q)=b}/below,u/{f(z)=u}/below,w/{f(x)=w}/below,v/{f(y)}/above}
  \node[vertex,label={\place:$\lab$}] at (\p) {};
\node[vertex,label={below:$t$}] at (t) {};
\node[font=\small] at (1.52,-.77) {Target};
\end{scope}
\end{tikzpicture}
\caption{A source triangle and the portion of the target triangulation that it covers. Along the image of $qx$, the vertices occur in the order $b,t,u,w$. Subdividing $qx$ at $z$ introduces the highlighted source edge $zy$, which maps onto the highlighted target edge joining $u$ to $f(y)$. The shaded triangle $zxy$ now maps onto a single target triangle. The triangle $qzy$ still maps onto two target triangles, separated by the edge from $t$ to $f(y)$.}\label{fig:edge}
\end{figure}

\section{Preliminaries}\label{sec:prelim}

A collection of polytopes or cones is \emph{closed under taking faces} if every face of each member also belongs to the collection. A \emph{geometric polyhedral complex} is a finite collection of convex polytopes with this property in which any two polytopes are disjoint or meet in a common face. Its members are its \emph{cells}. The complex is \emph{simplicial} if its cells are simplices. A \emph{subdivision}, or \emph{refinement}, of a complex $X$ has the same \emph{support} $|X|$ (the union of its cells), and each of its cells lies in a cell of $X$. A \emph{facet} is a face of codimension $1$. For a polytope or cone $P$, write $\relint P$ and $\partial P$ for its \emph{relative interior} and \emph{relative boundary}, taken in its affine hull. For a cone $F$ this hull is its linear span, denoted by $\Span F$.

Write $\pos{v_1,\ldots,v_s}$ for the cone of nonnegative linear combinations of $v_1,\ldots,v_s$, with the empty family generating $\{0\}$. Such a cone is \emph{polyhedral}. It is \emph{pointed} if it contains no line and \emph{simplicial} if its generators can be chosen linearly independent. A \emph{face} of a cone $\sigma$ is the zero set in $\sigma$ of a linear form nonnegative on $\sigma$. Its $1$-dimensional faces are its \emph{extreme rays}. A \emph{ray} is a cone $\R_{\ge0}r$ with $r\ne0$. It is an \emph{interior ray} of $\sigma$ if $r\in\relint\sigma$. We use the same letter for a ray and a chosen nonzero generator. Thus $r\subseteq\sigma$ refers to the ray, whereas a vector identity involving $r$ refers to its generator. We write $\pos{r,H}$ for the cone generated by $r$ and a cone $H$. The faces of a simplicial cone are generated by the subsets of its extreme rays. The \emph{facet opposite} an extreme ray of a simplicial cone is generated by all its other extreme rays.

A \emph{fan} is a nonempty finite collection of pointed polyhedral cones closed under taking faces, with the intersection of any two cones a face of each. Support and refinement are defined as for polyhedral complexes. The \emph{rays} of a fan are its $1$-dimensional cones. A cone is \emph{maximal} in a fan if no other cone of the fan properly contains it. The \emph{dimension} of the fan is the largest dimension of its cones. The fan is \emph{simplicial} if its cones are simplicial and \emph{complete} if its support is the ambient space. A nonempty subcollection closed under taking faces is a \emph{subfan}. For a nonempty union $U$ of cones, the cones contained in $U$ form the \emph{induced subfan} on $U$.

For example, embed a geometric simplicial complex at height $1$ and form the cone $\{t(x,1):x\in S,\ t\ge0\}$ over each simplex $S$. These cones, together with $\{0\}$, form a simplicial fan.

A \emph{triangulation} of a cone $F$ or its boundary is a simplicial fan with that support. The maximal cones of a triangulation of $F$ have dimension $\dim F$. Any facet of such a cone meeting $\relint F$ is an \emph{interior facet} and belongs to exactly two maximal cones.

Let $A$ be a fan and let $a\subseteq|A|$ be a ray. There is a unique cone $G$ of $A$ having $a$ as an interior ray. The \emph{star subdivision} of $A$ with \emph{center} $a$ retains all cones omitting $G$ and replaces each cone $\sigma\in A$ containing $G$ by the cones $\pos{a,H}$ and their faces, where $H$ ranges over the facets of $\sigma$ omitting $a$. Iterating gives a \emph{stellar refinement}. Star subdivision preserves simpliciality. In a simplicial fan subdivision at an existing ray is trivial. If a subfan contains $a$ in its support, subdivision of $A$ at $a$ induces the same star subdivision on that subfan.

Fix ambient coordinates and a subfield $k\subseteq\R$. A fan is \emph{defined over $k$} if each ray has a generator with coordinates in $k$. A map linear on its cones is defined over $k$ if each piece extends to a linear map with matrix over $k$.

\section{Reduction to the fan theorem}\label{sec:reduction}

The image of a source cone under a linear map may meet the relative interiors of several target cones. We say that a map \emph{maps cones onto cones} if the image of every source cone is itself a cone of the target fan.

\begin{theorem}\label{thm:fan}
Let $A,D$ be finite simplicial fans and let $f\colon |A|\to |D|$ be continuous and linear on each cone of $A$. There are stellar refinements $A'$ of $A$ and $D'$ of $D$ for which $f$ maps every cone $\sigma\in A'$ onto a cone of $D'$. If $A,D$ and $f$ are defined over a subfield $k\subseteq\R$, each new ray can be chosen to have a generator with coordinates in $k$.
\end{theorem}

We defer the proof of Theorem~\ref{thm:fan} to Section~\ref{sec:proof}. To apply it to a PL map, we first need a stellar refinement on whose simplices the map is affine. The affine version of Lemma~\ref{lem:cut} gives this refinement.

\begin{lemma}\label{lem:cut}
Let $A$ be a simplicial fan and let $g_1,\ldots,g_s$ be continuous real-valued functions on $|A|$, linear on each cone. There is a stellar refinement $A'$ of $A$ such that, for every cone $\sigma\in A'$ and every $i$, the restriction $g_i|_\sigma$ is everywhere nonnegative or everywhere nonpositive.
\end{lemma}
\begin{proof}
Fix one function $g$. If its values at the generators of a $2$-dimensional cone have strictly opposite signs, subdivide at the interior ray where $g$ vanishes. Every newly formed $2$-dimensional cone has this ray as a generator. The number of $2$-dimensional cones on which $g$ takes both signs therefore decreases. When none remain, $g$ is nonnegative or nonpositive on each cone, since any two distinct extreme rays of a simplicial cone span a face. Further subdivisions preserve this property, so the construction applies successively to the $g_i$.
\end{proof}

Let $Q\subseteq|A|$ be a polyhedral cone that we wish to make the support of a subfan. Write $Q=\{v:\ell_j(v)\ge0\text{ for all }j\}$ using finitely many linear forms, expressing each equation for its span as two inequalities. Apply Lemma~\ref{lem:cut} to the forms $\ell_j$. If the relative interior of a cone $\tau$ of the refinement meets $Q$, every inequality holds throughout $\tau$. Indeed, a form nonpositive on $\tau$ that attains zero in $\relint\tau$ vanishes on $\tau$. Every point of $Q$ belongs to the relative interior of such a cone, so $Q$ is the support of a subfan. Taking all the inequalities together treats finitely many prescribed cones.

The same proof gives the affine version of Lemma~\ref{lem:cut} for complexes. Subdivide each edge whose endpoint values have strictly opposite signs at the zero of the affine function. In this way finitely many prescribed convex cells in $|X|$ become unions of simplices of one stellar refinement of $X$. Hudson obtains this conclusion by derived subdivisions, each of which stars the faces in decreasing order of dimension \cite[Chapter~I, Lemma~1.5]{Hudson}.

\begin{proof}[Deduction of Theorem~\ref{thm:pl} from Theorem~\ref{thm:fan}]
Choose a finite polyhedral subdivision of $X$ on whose cells $f$ is affine. Applying the affine version of Lemma~\ref{lem:cut} to the hyperplanes defining these cells gives a stellar refinement of $X$ in which every cell is a union of simplices. The restriction of $f$ to each simplex of this refinement is therefore affine.

Take the fans of cones over the refined source complex and over $Y$ at height $1$. Extend $f$ to a map of their supports by $0\mapsto0$ and $t(x,1)\mapsto t(f(x),1)$ for $t>0$. For an affine piece $x\mapsto Mx+c$, the extension is given on its cone by the linear formula $(v,t)\mapsto(Mv+tc,t)$. Theorem~\ref{thm:fan} gives stellar refinements on which the extension maps cones onto cones. In particular, the image of each source ray is a target cone of dimension at most $1$. This image is a ray because the extension preserves the positive height of every nonzero point on the source ray. Taking sections at height $1$ turns rays into vertices and positive-dimensional cones into simplices. Consider a star subdivision of either fan at a ray $a$, and let $p$ be the point where $a$ meets the section. Slicing the replacement cones gives precisely the cones from $p$ over the facets of the affected simplices that omit $p$. The induced subdivision of the section is therefore the stellar subdivision at $p$. On the resulting stellar refinements, $f$ takes vertices to vertices and maps each source simplex onto a target simplex, so it is simplicial.

If $X,Y$ and $f$ are defined over $k$, choose the subdivision on which $f$ is affine and its defining inequalities over $k$. The zeros used to subdivide edges then have coordinates in $k$. The homogenized fans and map are defined over $k$, and a ray with generator over $k$ meets the section in a point over $k$.
\end{proof}

\section{Regular refinements and lifting subdivisions}\label{sec:target}

We now turn to the proof of Theorem~\ref{thm:fan}. We shall refine the triangulation of a target cone so that a convex function determines the order of the source subdivisions in Lemma~\ref{lem:radial}. We must also lift these target subdivisions over the part of the source on which the map already takes cones onto cones.

Let $F$ be a pointed polyhedral cone. A triangulation $C$ of $F$ is \emph{regular} if its maximal cones are precisely the maximal domains of linearity of some continuous convex positively homogeneous function on $F$. A stellar refinement of $C$ is a \emph{regular stellar refinement} if the refined triangulation is regular.

A function exhibiting the regularity of $C$ is called a \emph{support function} for $C$. To test whether a given continuous function $h\colon F\to\R$ that is linear on the cones of $C$ supports $C$, write $L_T$ for the linear form on $\Span F$ extending $h|_T$ for each maximal cone $T$. If two maximal cones $T,U$ share an interior facet, say that $h$ is \emph{strictly convex across the facet} if
\[
                         L_T(x)<L_U(x)\qquad(x\in\relint U).
\]
The difference $L_U-L_T$ vanishes on the span of the facet, so it suffices to check the inequality at one such $x$. Equivalently, the slope of $h$ increases strictly along a segment that crosses the facet transversely from $T$ to $U$. The function $h$ supports $C$ precisely when this condition holds across every interior facet. Indeed, the condition gives convexity on every segment crossing successive facets in their relative interiors, hence on every segment by continuity. The strict inequalities ensure that no domain of linearity extends across an interior facet.

For a support function $h$ and any maximal cone $T$, convexity gives $L_T\le h$ on $F$. The equality set is a convex cone containing $T$ on which $h$ is linear, so it equals $T$ by maximality.

On a hyperplane section meeting each ray of $F$ once, the existence of a regular stellar refinement in Lemma~\ref{lem:regular} is due to Izmestiev and Schlenker \cite[Lemma~2.9]{IS}. We give their perturbation argument for cones. Adiprasito and Izmestiev show that every triangulation of a convex polytope has an iterated derived subdivision that is regular \cite[Theorem~5]{AI}.

\begin{lemma}\label{lem:regular}
Every triangulation of a pointed polyhedral cone has a regular stellar refinement. Every stellar refinement of a regular triangulation is regular.
\end{lemma}
\begin{proof}
We first show that stellar subdivision preserves regularity. Consider a star subdivision of a triangulation $C$ at a ray not already in $C$. Choose a generator of each ray of $C$ and a generator $r$ of the subdivision ray. Given a function $s$ continuous and linear on the cones of $C$, define $s_\delta$ on the subdivided fan by prescribing the values of $s$ at the generators of $C$, giving $r$ the value $s(r)-\delta$ for $\delta>0$, and interpolating linearly. In a maximal cone $T=\pos{v_1,\ldots,v_d}$ of $C$ containing $r$, write $r=\sum_i\mu_i v_i$ and $x=\sum_i\lambda_i v_i$ with $\mu_i,\lambda_i\ge0$. In each maximal cone of the induced subdivision of $T$ containing $x$, the coefficient of $r$ in the expansion of $x$ is the largest $t$ for which $x-tr\in T$. Hence
\[
                s_\delta(x)=s(x)-\delta\min_{i:\,\mu_i>0}\frac{\lambda_i}{\mu_i}.
\]
On $T$ this is the maximum of linear forms. For each $i$ with $\mu_i>0$, the minimum is attained at $i$ exactly on $\pos{r,H_i}$, where $H_i$ is the facet of $T$ opposite $v_i$. Thus $s_\delta$ is strictly convex across every new interior facet inside $T$. Consider now a facet shared by two maximal cones of $C$. Along each part of the facet in the star subdivision, the linear forms on its two sides depend continuously on $\delta$ and specialize at $\delta=0$ to the respective linear forms of $s$. Every strict inequality for $s$ across a facet of $C$ therefore persists across all its constituent facets for sufficiently small $\delta>0$. There are finitely many inequalities. In particular, if $s$ supports $C$, then $s_\delta$ supports the star subdivision. Iteration proves that every stellar refinement of a regular triangulation is regular.

To construct a regular stellar refinement of an arbitrary triangulation, denote the given triangulation by $C_0$. For each hyperplane spanned by a facet of a maximal cone of $C_0$, choose a linear form $\ell_i$ on $\Span F$ having that hyperplane as its kernel. Apply Lemma~\ref{lem:cut} to the $\ell_i$. Starting with $s=0$, apply the perturbation at each subdivision, choosing $\delta$ small enough to preserve strict convexity across every facet interior to a maximal cone of $C_0$. The resulting $s$ supports the induced triangulation on each of these maximal cones.

Set $g=\sum_i|\ell_i|$. On two adjacent maximal cones of the final refinement, either each $\ell_i$ has the same sign on both relative interiors, or some $\ell_i$ changes sign. In the first case their common facet is contained in none of the cutting hyperplanes, so the two cones lie in the same maximal cone of $C_0$. Across this facet $s$ is strictly convex and $g$ is linear. In the second case $|\ell_i|$ is strictly convex across the facet and all other summands are convex. Thus $g$ is strictly convex there, even if the restrictions of $s$ across the facet are linear or fail to be convex. For sufficiently small $\epsilon>0$, $g+\epsilon s$ is strictly convex across every interior facet, and is therefore a support function for the final triangulation.
\end{proof}

Suppose $f$ already maps the cones of a source subfan onto target cones. Lemma~\ref{lem:lift} shows how to preserve this property when the target is subdivided at a ray.

\begin{lemma}\label{lem:lift}
Let $A,D$ be simplicial fans, $P$ a subfan of $A$, and $f\colon |A|\to |D|$ a map linear on each cone of $A$. Suppose that for every cone $\sigma\in P$, its image $f(\sigma)$ is a cone of $D$. For every star subdivision $D'$ of $D$, there is a stellar refinement $A'$ of $A$ with centers in $|P|$ such that every cone of the induced subfan of $A'$ on $|P|$ maps onto a cone of $D'$.
\end{lemma}
\begin{proof}
Let $a$ be the center of the target subdivision and $G$ the cone of $D$ having $a$ as an interior ray. If $G$ is a ray, the target subdivision is the identity and we may take $A'=A$. Suppose $\dim G\ge2$. For each cone $\rho\in P$ mapping bijectively onto $G$, subdivide $A$ at the ray $(f|_\rho)^{-1}(a)$. The selected cones $\rho$ have the same dimension, so none contains another, and subdividing one leaves the others intact. After the star at $\rho$, every replacement cone omits a ray of $\rho$, so no cone contains $\rho$ then or after further refinement. Let $A'$ denote the resulting fan.

Take a cone $\tau$ of $A'$ contained in a cone $\sigma\in P$, and set $H=f(\sigma)$. The rays of $\tau$ consist of rays already in $A$ and rays introduced by the indicated subdivisions. Each ray of the first kind is a face of $\sigma$ belonging to $P$, so it maps to zero or onto a ray of $H$. Their images generate a face $H_0$ of the simplicial cone $H$. We claim that $H_0$ omits at least one ray of $G$. Otherwise, choosing one ray of $\tau$ from $A$ over each ray of $G$ gives a face $\rho$ of $\sigma$ mapping bijectively onto $G$. Then $\tau$ would contain $\rho$, contrary to the preceding paragraph.

If every ray of $\tau$ belongs to $A$, then $f(\tau)=H_0$. This face omits a ray of $G$, so it is retained in $D'$. Otherwise $\tau$ contains a subdivision ray, whose image $a$ lies in $H$. Since $a$ meets $\relint G$, the fan intersection property makes $G$ a face of $H$. Choose an extreme ray of $G$ omitted by $H_0$. The facet $H_1$ opposite this ray in $H$ contains $H_0$ and omits $G$. The target subdivision contains $\pos{a,H_1}$ and thus its face $\pos{a,H_0}=f(\tau)$.
\end{proof}

For example, consider a triangle mapping affinely onto a segment, with two vertices over one endpoint. A subdivision at the midpoint of the segment lifts to subdivisions of the two source edges mapping onto the segment. For a barycentric subdivision of the target, Barmak \cite[Remark~5.2]{Barmak} describes how to choose the new source vertices over the barycenters of their image simplices, attributing the construction to Cohen \cite[Remark~(1)]{Cohen}. For one target star, Solecki subdivides all faces of an abstract simplicial complex mapping onto the chosen face \cite[\S1.4]{Solecki}. In Lemma~\ref{lem:lift} it suffices to subdivide those faces of $P$ mapping bijectively onto it.

\section{Projection along an interior ray}\label{sec:local}

Let $F$ be a pointed polyhedral cone of dimension $d\ge1$ and $b$ an interior ray of $F$. Choose a linear form $\ell$ positive on $F\setminus\{0\}$. Each ray in $F$ with generator $r$ meets the \emph{transverse section} $Q=F\cap\{\ell=1\}$ at the point $\bar r=r/\ell(r)$. In this notation the points $b,u,w$ in Figure~\ref{fig:edge} are the section points $\bar b,\bar u,\bar w$. The edge subdivision in Figure~\ref{fig:edge} requires a target vertex strictly between two others. For three distinct rays with generators $b,u,w$, the point $\bar u$ lies strictly between $\bar b$ and $\bar w$ precisely when
\begin{equation}\label{eq:pair}
                 u=\alpha b+\beta w,\qquad \alpha,\beta>0,
\end{equation}
for some $\alpha,\beta$. To find such a pair in every maximal cone omitting $b$, we apply Theorem~\ref{thm:fan} to the projection along $b$. The target of this projection has dimension $d-1$, so the inductive hypothesis suffices.

\begin{lemma}\label{lem:pair}
Assume Theorem~\ref{thm:fan} for targets of dimension less than $d$. Every triangulation of $F$ admits a stellar refinement containing $b$ as a ray in which each maximal cone omitting $b$ has two extreme rays with generators $u,w$ satisfying \eqref{eq:pair}. In the induced triangulation of $Q$, radial projection from $\bar b$ maps each simplex disjoint from $\bar b$ onto a simplex of the boundary triangulation.
\end{lemma}
\begin{proof}
Subdivide the given triangulation at $b$ if necessary. Let $V=\Span F$, let $\R b$ denote the line spanned by $b$, and equip the quotient $V/\R b$ with a complete simplicial fan, for instance the coordinate orthants in a basis of this quotient. The quotient has dimension $d-1$. Apply the inductive hypothesis to the restriction $\pi\colon F\to V/\R b$ of the quotient map. This gives a stellar refinement $C$ of the triangulation of $F$ and a stellar refinement $\mathcal E$ of the quotient fan such that $\pi(T)\in\mathcal E$ for each $T\in C$.

Let $T$ be a maximal cone of $C$ omitting $b$. Its $d$ extreme rays have nonzero images, since $F$ is pointed and $F\cap\ker\pi=\R_{\ge0}b$. Each image is a ray in $\mathcal E$ contained in $\pi(T)$, hence an extreme ray of the simplicial cone $\pi(T)$. This cone has at most $d-1$ extreme rays. Two generators $u,w$ of $T$ therefore satisfy $\pi(u)=\beta\pi(w)$ for some $\beta>0$. They generate distinct rays, so $u-\beta w$ is a nonzero multiple of $b$. Interchanging $u,w$ if necessary gives \eqref{eq:pair}.

For the assertion about radial projection, observe that each line parallel to $b$ in $V$ meets $F$ in a half-line with a unique boundary endpoint. Indeed, all the facet inequalities of $F$ are strict on a generator of $b$. Along a line in that direction each inequality gives a lower bound on the line parameter, and their maximum determines the endpoint. It follows that $\pi$ maps $\partial F$ bijectively onto $V/\R b$. The cones of $C$ contained in $\partial F$ map isomorphically onto cones of $\mathcal E$, and their images form a subfan with support $V/\R b$. Hence this subfan equals $\mathcal E$.

Now let $T$ be any nonzero cone of $C$ omitting $b$. There is a unique cone $H$ of the boundary triangulation with $\pi(H)=\pi(T)$. Each $x\in T$ thus has a unique $y\in H$ with $\pi(y)=\pi(x)$, and every $y\in H$ occurs in this way. For $x\in T\cap Q$ the endpoint $y$ is nonzero and $x=y+tb$ with $t\ge0$. Consequently $y/\ell(y)$ is the boundary point on the ray from $\bar b$ through $x$. Scaling $x$ scales $y$ by the same factor, so the radial image of $T\cap Q$ is precisely $H\cap Q$. For a positive-dimensional simplex containing $\bar b$, projection away from $\bar b$ has the same image as projection of the face opposite $\bar b$, since each ray from $\bar b$ through another point of the simplex meets that face.
\end{proof}

A pair $u,w$ given by Lemma~\ref{lem:pair} can depend on the maximal target cone. To subdivide a source edge one must use the same point in every incident simplex. We shall use a support function to choose $w$ so that a single $u$ works for all the target cones still to be treated that contain $w$. We can obtain the required regular triangulation by applying Lemma~\ref{lem:regular} before Lemma~\ref{lem:pair}, since stellar subdivisions preserve regularity.

Let $B$ triangulate the boundary of a pointed polyhedral cone $\sigma$, and let $q$ be an interior ray of $\sigma$. The triangulation obtained by \emph{coning $B$ from $q$}, denoted by $q*B$, consists of the cones $\pos{q,\tau}$, one for each cone $\tau\in B$, together with their faces. Write $\operatorname{sd}_a$ for star subdivision at a ray $a$. For $a\subseteq |B|$ one has
\begin{equation}\label{eq:cone-restrict}
              \operatorname{sd}_a(q*B)=q*\operatorname{sd}_a B.
\end{equation}
Indeed, if a cone $\tau\in B$ contains $a$, the facets of $\pos{q,\tau}$ omitting $a$ are exactly the cones from $q$ over the facets of $\tau$ omitting $a$. Cones over the other members of $B$ are unchanged.

More generally, suppose $K$ triangulates $\sigma$ and contains the ray $q$. The \emph{link} $\operatorname{lk}_K(q)$ is the subfan consisting of the cones $\tau\in K$ for which $q\nsubseteq\tau$ and $\pos{q,\tau}\in K$.
Each cone of $K$ containing $q$ has $q$ as an extreme ray and is uniquely of the form $\pos{q,\tau}$, where $\tau$ is its facet opposite $q$. For $K=q*B$ this link is $B$.

\begin{lemma}\label{lem:radial}
Let $C$ be a regular triangulation of $F$ containing $b$ as a ray. Suppose every maximal cone of $C$ omitting $b$ has generators $u,w$ of distinct extreme rays satisfying \eqref{eq:pair}. Let $\sigma$ be a pointed polyhedral cone, $q$ an interior ray of $\sigma$, and $B$ a triangulation of $\partial\sigma$. Let $f\colon\sigma\to F$ be linear and carry $q$ onto $b$. Suppose $f$ maps every cone $\tau\in B$ onto a cone of $C$. There is a sequence of star subdivisions of $q*B$, each centered at an interior ray of a $2$-dimensional cone containing $q$, after which every source cone maps onto a cone of $C$.
\end{lemma}

\begin{proof}
Fix a support function $h$ for $C$ and generators of $q,b$ with $f(q)=b$. Throughout the proof $C$ is fixed. We first construct a decreasing sequence of subfans of $C$ by deleting one ray and the cones containing it at each step. We then realize these deletions by subdivisions of the source.

Start with $R_0=C$. Suppose $R_i$ has been constructed and each of its maximal cones has dimension $d$, as holds for $i=0$. If every maximal cone of $R_i$ contains $b$, the sequence is complete. Otherwise choose a maximal cone $T$ of $R_i$ minimizing $L_T(b)$, where $L_T$ is the linear form agreeing with $h$ on $T$. This value is the directional derivative of $h$ along the chosen generator $b$ at any point of $\relint T$. (For this ordering by directional derivatives, compare Morelli \cite{Morelli} and the proofs of \cite[Proposition~4.4]{AMR} and \cite[Lemma~2.7]{IS}.) For each maximal cone $U$ we have $L_U(b)\le h(b)$, with equality exactly when $U$ contains $b$. The minimum is therefore strictly less than $h(b)$, and $T$ omits $b$.

Take $u,w$ in $T$ as in \eqref{eq:pair}. We claim that every maximal cone $S$ of $R_i$ containing $w$ also contains $u$ and attains the same minimum as $T$. Every linear form $M$ on $\Span F$ satisfies
\begin{equation}\label{eq:height}
                      \alpha M(b)=M(u)-\beta M(w).
\end{equation}
For $M=L_S-L_T$, equality with $h$ at $w$ gives $M(w)=0$. At $u$, $L_S(u)\le h(u)=L_T(u)$, so $M(u)\le0$. Minimality of $L_T(b)$ gives $M(b)\ge0$. Thus \eqref{eq:height} forces $M(b)=M(u)=0$. In particular $L_S(u)=h(u)$, which places $u$ in $S$. Since the ray through $u$ belongs to $C$, it is an extreme ray of~$S$.

Record the pair $(w,u)$, listing the ray to be deleted first, and set
\[
                  R_{i+1}=\{H\in R_i:w\nsubseteq H\}.
\]
We verify that every cone retained in $R_{i+1}$ still lies in a $d$-dimensional cone of $R_{i+1}$. Consider a removed maximal cone $S$. Each of its faces omitting $w$ lies in its facet $E$ opposite $w$. Since $b\in\relint F$, $\alpha>0$, and $\beta w\in F$, the vector $u=\alpha b+\beta w$ lies in $\relint F$. The facet $E$ contains $u$, so it meets $\relint F$ and is an interior facet of the triangulation $C$. Let $S'$ be the other maximal cone of $C$ incident to $E$. The form $L_{S'}-L_T$ vanishes at $u$ and is negative at $w$, since $w\notin S'$. Equation~\eqref{eq:height} gives $L_{S'}(b)>L_T(b)$, as illustrated in Figure~\ref{fig:height}. Every maximal cone deleted at an earlier step attained the minimum in a subfan that still contained $T$, so its value at $b$ was at most $L_T(b)$. Hence $S'$ is still in $R_i$ and belongs to $R_{i+1}$ since it omits $w$. It contains every retained face of $S$, so every retained face still belongs to a $d$-dimensional cone of $R_{i+1}$. The construction terminates after finitely many steps because each removes a ray. The maximal cones containing $b$ survive every deletion, since their value at $b$ is $h(b)$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
\coordinate (B) at (0,0); \coordinate (U) at (2.45,0); \coordinate (W) at (5.30,0);
\draw[guide] (0,-1.12)--(0,1.02);
\draw[guide] (2.45,-1.12)--(2.45,.90);
\draw[guide] (5.30,-1.12)--(5.30,.92);
\draw[move,thick] (0,-.94)--(5.30,0);
\draw[support,thick,dashed] (0,.80)--(2.45,0)--(5.30,{-.80*(5.30-2.45)/2.45});
\draw[black,semithick] (0,0)--(5.30,0);
\node[left] at (0,0) {$0$};
\node[left,text=move] at (0,-.94) {$M$};
\node[left,text=support] at (0,.80) {$L_{S'}-L_T$};
\foreach \p/\xx in {b/0,u/2.45,w/5.30}{\node[vertex] at (\xx,0) {};\node[below] at (\xx,-1.10) {$\bar{\p}$};}
\end{tikzpicture}
\caption{Restrictions of linear forms to the line through the section points $\bar b,\bar u,\bar w$. The solid sloping line illustrates the excluded possibility $M(\bar u)<0$ for $M=L_S-L_T$. Since $M(\bar w)=0$, this would give $M(\bar b)<0$, contrary to minimality. The dashed line represents $L_{S'}-L_T$ for the adjacent cone across $E$. It vanishes at $\bar u$ and is negative at $\bar w$, so it is positive at $\bar b$.}\label{fig:height}
\end{figure}

It remains to construct source triangulations $J_i$ corresponding to the subfans $R_i$. At stage $i$ we require
\[
 \begin{aligned}
 f(\tau)&\in R_i &&\text{for every cone }\tau\in\operatorname{lk}_{J_i}(q),\\
 f(\gamma)&\in C &&\text{for every cone }\gamma\in J_i\text{ omitting }q.
 \end{aligned}
\]
For $J_0=q*B$, the link of $q$ is $B$, and its cones are exactly the cones of $J_0$ omitting $q$. Both conditions therefore hold by the hypothesis on $B$, since $R_0=C$.

Suppose $J_i$ has the two stated image properties and $(w,u)$ is the pair recorded in passing from $R_i$ to $R_{i+1}$. For each link ray $x$ mapping onto $w$, subdivide $\pos{q,x}$ at the unique interior ray mapping onto the ray through $u$. In fact, if $f(x)=cw$ with $c>0$ for a generator of $x$, the restriction to $\pos{q,x}$ is a linear isomorphism onto $\pos{b,w}$. By \eqref{eq:pair} the required ray has generator $z=\alpha q+(\beta/c)x$ and $f(z)=u$.

To check the image properties as these subdivisions are performed, consider any affected cone $\pos{q,\tau}$, where $\tau$ is a cone of the link containing $x$. Let $\eta$ be the facet of $\tau$ opposite $x$, so $\tau=\pos{x,\eta}$. The two replacement cones are
\[
                \pos{q,z,\eta}\qquad\text{and}\qquad\pos{z,x,\eta}
\]
(Figure~\ref{fig:edge}). Every new face omitting $q$, including the link face $\pos{z,\eta}$, is a face of the second cone. A maximal cone $S$ of $R_i$ containing $f(\tau)$ contains $w$ and hence $u$ by the choice of the pair. Each ray of $\pos{z,x,\eta}$ maps onto a ray of $S$ or to zero. Since $S$ is simplicial, each face of this cone maps onto a face of $S$. Thus both image properties hold with $R_i$ after each subdivision, even if several rays of one link cone map onto $w$. Subdivision removes $x$ from the link because $\pos{q,x}$ is no longer a cone, preserves every other $2$-dimensional cone containing $q$, and introduces only the link ray through $z$. Since $f(z)=u\ne w$, the number of link rays mapping onto $w$ strictly decreases.

Let $J_{i+1}$ be the triangulation when no such ray remains. Each link image is now a cone of $R_i$ generated by rays other than $w$, so it belongs to $R_{i+1}$. The images of all cones omitting $q$ belong to $C$, as required. Finally, let $R_j$ be the last subfan. For each cone $\tau\in\operatorname{lk}_{J_j}(q)$, a maximal cone of $R_j$ containing $f(\tau)$ has $b$ as an extreme ray. Thus $f(\pos{q,\tau})=\pos{b,f(\tau)}$ is a face of this simplicial cone. This accounts for all cones of $J_j$ containing $q$ and completes the proof.
\end{proof}

The following example shows how the support function in Lemma~\ref{lem:radial} determines which of two target vertices must be deleted first from the auxiliary subfan.

\begin{example}
In the plane let $\bar b=(0,0)$, $A=(-2,-1)$, $B=(2,-1)$ and $D=(0,2)$. Put $Q=\triangle ABD$, and let $m=A/2$ and $m'=B/2$ be the midpoints of $\bar bA$ and $\bar bB$. The target triangulation of $Q$, shown on the right in Figure~\ref{fig:order}, consists of the seven triangles
\[
 \bar bmm',\quad mm'B,\quad mAB,\quad
 \bar bm'D,\quad m'BD,\quad \bar bDm,\quad mDA.
\]
Embed the plane at height $1$ by $p\mapsto(p,1)$. Let $F$ be the cone over $Q$, let $C$ be the fan of cones over its target triangles and their faces, and take $b=(\bar b,1)$ as generator of the marked ray.

To specify a support function, choose the vertex values $\bar h(\bar b)=\bar h(m)=\bar h(m')=0$, $\bar h(A)=2$ and $\bar h(B)=\bar h(D)=1$. For each triangle $\Delta$, let $\ell_\Delta$ be the affine function on the plane taking these values at its three vertices. For example, $\ell_{mm'B}$ vanishes on the line $y=-1/2$ through $m,m'$ and takes the value $1$ at $B=(2,-1)$, so $\ell_{mm'B}(x,y)=-2y-1$. Interpolating in this way on each triangle gives $\bar h(v)-\ell_\Delta(v)\ge 1/2$ at every vertex $v$ outside $\Delta$. Thus the functions $\ell_\Delta$ are the affine pieces of a convex function on $Q$ with maximal domains of linearity the seven triangles. Denote its homogeneous extension by $h$. This is a support function for $C$, and for the cone $T$ over a triangle $\Delta$ its linear piece satisfies $L_T(p,1)=\ell_\Delta(p)$ on the section plane.

The numbers $L_T(b)=\ell_\Delta(\bar b)$ used in the deletion order now follow from the two midpoint relations. On either triangle containing $m,A$, affinity gives
\[
  \ell_\Delta(\bar b)=2\ell_\Delta(m)-\ell_\Delta(A)=2\cdot 0-2=-2.
\]
On either triangle containing $m',B$, the same calculation gives $2\cdot 0-1=-1$. On the three triangles containing $\bar b$ the value is $0$. Thus the first minimizers are $mAB$ and $mDA$, both giving $(w,u)=(A,m)$. After deleting $A$, the minimizers are $mm'B$ and $m'BD$, both giving $(B,m')$. Deleting $B$ first would fail because $mAB$ contains $B$ and omits its partner $m'$.

For the source, take a second copy of $F$ and let $f$ be the identity linear map from this copy to the target. We may then use the same coordinates in both height-$1$ sections. Initially the source triangle is triangulated by joining $\bar b$ to $A,B,D$. The first source subdivision inserts $m$ on $\bar bA$. The new source triangle $\bar bmB$ still covers two target triangles, but its edge $mB$ opposite $\bar b$ belongs to the remaining target subfan, as the link condition requires. The second subdivision inserts $m'$ on $\bar bB$ and gives exactly the seven target triangles.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round,line join=round]
\foreach \i/\shift in {1/0,2/5.5} {
  \begin{scope}[xshift=\shift cm]
    \coordinate (a) at (-2,-1); \coordinate (c) at (2,-1);
    \coordinate (d) at (0,2);   \coordinate (o) at (0,0);
    \coordinate (m) at (-1,-.5); \coordinate (n) at (1,-.5);
    \fill[move!14] (o)--(m)--(c)--cycle;
    \draw (a)--(c)--(d)--cycle;
    \draw (a)--(o)--(c) (o)--(d);
    \ifnum\i=1
      \draw[newedge] (d)--(m)--(c);
    \else
      \draw (d)--(m)--(c);
      \draw[newedge] (m)--(n)--(d);
      \node[vertex,label={right:$m'$}] at (n) {};
    \fi
    \foreach \p/\lab/\place in {a/A/below left,c/B/below right,d/D/above,
                                o/{\bar b}/above left,m/m/left}
      \node[vertex,label={\place:$\lab$}] at (\p) {};
  \end{scope}
}
\end{tikzpicture}
\caption{The two source subdivisions in their order of construction. Inserting $m$ on $\bar bA$ introduces the highlighted edges on the left. The shaded triangle $\bar bmB$ still contains two target triangles. On the right, inserting $m'$ on $\bar bB$ adds the edges $mm'$ and $m'D$. The source triangulation now coincides with the prescribed target triangulation.}\label{fig:order}
\end{figure}
\end{example}

\begin{remark}\label{rem:scaling}
Zeeman \cite[Chapter~IV, Lemma~21]{Zeeman} also makes a lower-dimensional projection simplicial. He uses it to subdivide a triangulated cone so that, for each simplex disjoint from the cone point, coning its radial image back to that point gives a union of simplices. The scaling theorem of Adiprasito and Pak \cite[Proposition~5.1, p.~1128]{AP} applies to any triangulated polytope and any prescribed interior point. To obtain a refinement having $\bar b$ as a vertex, first insert it if necessary and apply their proposition to $Q$ with $\bar b$ as anchor. The resulting triangulation is a scaled fin with horizon $\partial Q$. Thus each simplex disjoint from $\bar b$ projects onto a boundary simplex \cite[\S4.1]{AP}. For a full-dimensional simplex disjoint from $\bar b$, the same property applied to its vertices gives $d$ images among at most $d-1$ boundary vertices. Two coincide, giving \eqref{eq:pair}. Lemma~\ref{lem:pair} obtains the same property by applying the inductive hypothesis to projection along $b$.
\end{remark}

\section{Completion of the argument}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:fan}]
Fix a subfield $k\subseteq\R$ over which $A$, $D$ and $f$ are defined (taking $k=\R$ yields the unrestricted case). We induct on $n=\dim D$. If $n=0$, every cone of $A$ maps to $\{0\}$. Assume Theorem~\ref{thm:fan} for targets of dimension less than $n$.

First subdivide the source and target so that the image of each source cone is a union of target cones. Apply Lemma~\ref{lem:cut} to the coordinate functions of $f$, and denote the resulting subdivision of $A$ by $A_0$. Each new ray is the intersection of a $2$-dimensional cone with the kernel of a linear form over $k$. For each cone $\tau\in A_0$, its image $f(\tau)$ lies in a coordinate orthant and is therefore pointed. The images of the ray generators of $\tau$ generate $f(\tau)$. The span of $f(\tau)$ and the span of each of its facets are generated by vectors over $k$. Solving the corresponding linear equations gives span equations and facet inequalities over $k$. Apply Lemma~\ref{lem:cut} to the corresponding hyperplanes in the target for all cones $\tau\in A_0$. In the resulting subdivision $D_0$ of $D$, every $f(\tau)$ is a union of cones; this property persists under further target subdivision.

The cones of $A_0$ will index the rest of the construction. For each cone $\tau\in A_0$ of dimension at least $2$, choose a generator over $k$ on each extreme ray and let $q_\tau$ be their sum. Its ray is interior to $\tau$. Subdivide at the rays $q_\tau$ in decreasing order of $\dim\tau$, and denote the resulting source fan by $K_0$. When $\tau$ is reached, none of the preceding centers lies in $\tau$, so the star at $q_\tau$ cones its boundary triangulation from $q_\tau$. All subsequent centers in $\tau$ lie in its boundary. By \eqref{eq:cone-restrict}, each such subdivision cones the subdivision of the boundary from the same ray. Thus the triangulation of $\tau$ in $K_0$ is the cone from $q_\tau$ over the triangulation of $\partial\tau$ in $K_0$.

List the cones of $A_0$ of dimension at least $2$ as $\sigma_1,\ldots,\sigma_N$ in increasing order of dimension. With the target dimension fixed at $n$, we process one source cone at each step. Starting from $(K_0,D_0)$, we construct successive stellar refinements $(K_i,D_i)$ for $0\le i\le N$. For a refinement $K$ of $A_0$ and a cone $\tau\in A_0$, write $K|_\tau$ for its cones contained in $\tau$, and similarly for $\partial\tau$. Let $P_i$ be the subfan of $K_i$ consisting of the cones contained in some $\sigma_j$ with $j\le i$ or in a cone of $A_0$ of dimension at most $1$. We require
\[
 f(\gamma)\in D_i \quad(\gamma\in P_i), \qquad
 K_i|_\tau=q_\tau*(K_i|_{\partial\tau})
       \quad(\tau=\sigma_j,\ j>i).
\]
Thus $f$ maps cones onto cones over the part already treated, and the triangulation of each remaining cone is still determined by its boundary and its chosen interior ray. At $i=0$ the first condition holds because each ray of $A_0$ has image $\{0\}$ or a ray of $D_0$. The second follows from the construction of $K_0$.

For $i<N$, let $\sigma=\sigma_{i+1}$ be the next cone of $A_0$, and put $F=f(\sigma)$. Every proper face of $\sigma$ has dimension at most $1$ or precedes $\sigma$ in the list. Hence $K_i|_{\partial\sigma}\subseteq P_i$. If $\dim F\le1$, then $F$ is either $\{0\}$ or a ray of $D_i$. Every cone of $K_i|_\sigma$ thus maps onto a cone of $D_i$, and we can take $(K_{i+1},D_{i+1})=(K_i,D_i)$. For the rest of this step suppose $\dim F\ge2$. Write $q=q_\sigma$ and $b=f(q)$. The vector $b$ is the sum of the images of the chosen generators of $\sigma$. These images generate $F$, so $b\in\relint F$. Since $F$ is pointed and has positive dimension, $b$ spans an interior ray.

We first construct on $F$ the triangulation required by Lemma~\ref{lem:radial}. Since $F$ is a union of cones of $D_i$, the cones of $D_i$ contained in $F$ triangulate $F$. The construction in Lemma~\ref{lem:regular} gives a regular stellar refinement by cutting along facet hyperplanes. These hyperplanes are defined over $k$, so the subdivision rays may be chosen over $k$. Next apply Lemma~\ref{lem:pair} to this regular triangulation and the ray through $b$. Indeed, $\dim F\le n$, so the target of the projection along $b$ has dimension $\dim F-1<n$. Choose a basis of $\Span F/\R b$ represented by vectors with coordinates in $k$. Its orthants give a complete simplicial fan over $k$ in the quotient. The inductive hypothesis therefore gives the refinement in Lemma~\ref{lem:pair} over $k$. Denote the resulting triangulation of $F$ by $C$. It contains the ray through $b$, its maximal cones omitting $b$ have the pairs in \eqref{eq:pair}, and it is regular by the second assertion of Lemma~\ref{lem:regular}.

To pass from $F$ to the entire target, perform in $D_i$ the same sequence of star subdivisions at the same rays. The resulting target fan $D_{i+1}$ restricts to $C$ on $F$. The quotient fan used to construct $C$ plays no further role. Lift these target stars in order by Lemma~\ref{lem:lift}, starting with $P_i$ and using the subfan obtained from each lift for the next one. Each lift refines the entire source fan and makes the cones lying in $|P_i|$ map onto cones of the target subdivision at that step. The lifted rays are inverse images under linear isomorphisms over $k$ and hence are defined over $k$. Denote the source fan after these lifts by $\widehat K$. Each center lies in $|P_i|$, which meets each $\sigma_j$ with $j>i$ only in its boundary. Thus \eqref{eq:cone-restrict} preserves the cone from $q_{\sigma_j}$ over the boundary triangulation of each such $\sigma_j$. In particular, $\widehat K|_\sigma=q*(\widehat K|_{\partial\sigma})$. Every cone of $\widehat K|_{\partial\sigma}$ maps onto a cone of $D_{i+1}$ contained in $F$, hence onto a cone of $C$.

Keep $D_{i+1}$ fixed and apply Lemma~\ref{lem:radial} to this triangulation of $\sigma$. Extend its source subdivisions to $\widehat K$, obtaining $K_{i+1}$. The support function only orders the pairs of rays. For each pair choose generators $u,w$ over $k$. Linear independence of $b,w$ then gives $\alpha,\beta\in k$ in \eqref{eq:pair}. Choosing $x$ over $k$ also gives $c\in k$ in $f(x)=cw$. Thus each center has a generator $z=\alpha q+(\beta/c)x$ over $k$. As a positive combination of $q\in\relint\sigma$ and $x\in\sigma$, it lies in $\relint\sigma$. The subdivisions therefore preserve the triangulation on $|P_i|$, and Lemma~\ref{lem:radial} ensures that every cone of the resulting triangulation of $\sigma$ maps onto a cone of $D_{i+1}$. The only other cones of $A_0$ affected are proper cofaces of $\sigma$. In each of these, the new centers lie on the boundary, so \eqref{eq:cone-restrict} preserves the second condition as well.

At $i=N$ we have $P_N=K_N$. Thus $f$ maps every cone of $K_N$ onto a cone of $D_N$, as required.
\end{proof}

\section{Consequences}\label{sec:consequences}

In addition to giving an alternative proof of the common stellar refinement theorem of Adiprasito and Pak (\cite[Theorem~1.1]{AP}; Corollary~\ref{cor:ap} above), Theorem~\ref{thm:pl} gives common refinements for triangulations of a prescribed map. Theorem~\ref{thm:fan} also yields a flatness result for toric morphisms.

Fix a PL map $f\colon P\to Q$ between finite polyhedra. Consider the pairs $(X,Y)$ of finite geometric triangulations of $P,Q$ for which $f$ is simplicial. We order these pairs by \emph{componentwise stellar refinement}, writing $(X,Y)\le (X',Y')$ if $X'$ is a stellar refinement of $X$ and $Y'$ is a stellar refinement of $Y$. A poset is \emph{directed} if it is nonempty and each pair of elements has a common upper bound. Its \emph{order complex} is the simplicial complex whose vertices are its elements and whose simplices are its finite nonempty chains.

\begin{corollary}\label{cor:poset}
The poset of triangulation pairs making $f$ simplicial is directed, and the geometric realization of its order complex is contractible.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:pl} gives at least one such pair. Given two pairs, apply Corollary~\ref{cor:ap} first to their source triangulations and then to their target triangulations. This gives triangulations of $P$ and $Q$ refining both pairs stellarly. A further application of Theorem~\ref{thm:pl} makes $f$ simplicial on a pair of stellar refinements, which is the desired upper bound.

The realization of the order complex has its usual CW topology. For any finite subcomplex, directedness gives an upper bound for all its vertices. Adjoining that bound to any chain in the subcomplex still gives a chain. Thus the subcomplex lies in a cone in the order complex, with the upper bound as its vertex. The image of any continuous map from a sphere lies in a finite subcomplex by compactness, so the map is null-homotopic. The realization is therefore weakly contractible and hence contractible by Whitehead's theorem.
\end{proof}

Mn\"ev conjectured that the order complex of the linear triangulations of a simplex, ordered by stellar refinement, is contractible. He observed that a common stellar refinement for every two triangulations would suffice \cite[\S1.1, conjecture following Theorem~B]{Mnev}. The theorem of Adiprasito and Pak \cite[Theorem~1.1]{AP} therefore already implies Mn\"ev's conjecture. For the identity map of a simplex, the two triangulations in a simplicial pair coincide, as in the proof of Corollary~\ref{cor:ap}. Corollary~\ref{cor:poset} recovers the conjecture in this case and extends the conclusion to triangulations of a prescribed PL map. For countable locally finite triangulations admitting a common subdivision, Iannella and Weinstein \cite[Theorem~1.1 and \S2]{IW} construct a common subdivision by locally finite sequences of stellar subdivisions.

For the toric application, let $\varphi\colon N_X\to N_Y$ be the map of lattices inducing a toric morphism, and let $\varphi_\R$ denote its extension to the associated real vector spaces. Then $\varphi_\R$ sends each source cone into a target cone. A surjective toric morphism is \emph{equidimensional} precisely when $\varphi_\R$ maps every source cone \emph{onto} a target cone \cite[Lemma~4.1]{AK}. A rational subdivision of either fan induces a proper birational morphism, called a \emph{toric modification} \cite[Example~3.4.12]{CLS}. Abramovich and Karu use projective subdivisions to obtain equidimensionality for surjective toroidal morphisms with nonsingular base \cite[Proposition~4.4]{AK}. For a proper surjective toric morphism, Theorem~\ref{thm:fan} allows us to take star subdivisions on both sides. The centers can be arbitrary rational rays, corresponding to \emph{weighted toric blowups}. Oda's original strong factorization conjecture requires ordinary blowups along smooth invariant centers \cite[Chapter~I, \S9, p.~60]{Oda}.

\begin{corollary}\label{cor:toric}
Let $X\to Y$ be a proper surjective morphism of normal complex toric varieties induced by a map of fans. There are toric modifications $X'\to X$ and $Y'\to Y$, each induced by a sequence of star subdivisions, such that the induced morphism $X'\to Y'$ is flat and $Y'$ is smooth.
\end{corollary}
\begin{proof}
First make the two fans simplicial by rational star subdivisions \cite[Proposition~11.1.7]{CLS}. These subdivisions preserve both supports, so $\varphi_\R$ still sends the source support into the target support. We may therefore apply Theorem~\ref{thm:fan} to the restriction of $\varphi_\R$ to the source support, with $k=\mathbb Q$. It gives further stellar refinements for which $\varphi_\R$ maps every source cone onto a target cone. Resolve the resulting target fan by rational star subdivisions \cite[Theorem~11.1.9]{CLS}. Lift each of these subdivisions to the source by Lemma~\ref{lem:lift}, thereby preserving the property that source cones map onto target cones. In the construction of Lemma~\ref{lem:lift}, each lifted ray is the inverse image of a rational ray under a linear isomorphism over $\mathbb Q$, so it is rational.

Let $g\colon X'\to Y'$ be the induced map. It is proper because $Y'\to Y$ is separated and the composite $X'\to Y'\to Y$ equals the proper map $X'\to X\to Y$. The modifications induce isomorphisms on the dense tori, so $g$ is dominant because $X\to Y$ is dominant. A proper dominant map is surjective. Since every source cone maps onto a target cone, Abramovich and Karu's criterion \cite[Lemma~4.1]{AK} gives equidimensionality. By Hochster's theorem the normal toric source is Cohen--Macaulay \cite[Theorem~9.2.9]{CLS}. The target is smooth, so miracle flatness gives flatness of $g$ \cite[Remark~4.6]{AK}.
\end{proof}

The fibers of the equidimensional morphism $g$ in Corollary~\ref{cor:toric} are reduced precisely when $\varphi(\sigma\cap N_X)=\varphi_\R(\sigma)\cap N_Y$ for every source cone $\sigma$ \cite[Lemma~5.2]{AK}. The finite flat map $t\mapsto t^2$ on $\mathbb A^1_{\mathbb C}$, for example, has fiber $\operatorname{Spec}(\mathbb C[t]/(t^2))$ over $0$, and its one-dimensional fan admits no nontrivial star subdivision. \emph{Weak semistability} also requires $U_{X'}=g^{-1}(U_{Y'})$ for the chosen toroidal open sets \cite[Definition~0.1]{AK}. For the dense tori this excludes nonzero source cones mapping to zero.

\section*{Acknowledgments}
This work was conducted while I was visiting the Technological Innovation, Entrepreneurship, and Strategic Management (TIES) Group at the MIT Sloan School of Management; I greatly appreciate their hospitality.

\section*{Provenance and use of generative AI}
The argument here grew out of an attempt to understand the structure of the Adiprasito--Pak proof \cite{AP}, which I came across while working on a vaguely related problem in convex geometry.

I used LLMs---principally GPT-6.2 Astra, Claude Opus 5.5, and Gemini 4 Neon\footnote{Accessed in part via Poe with the support of Quora, where I am an advisor.}---to help develop, check, and refine the argument, as well as to assist with literature review and synthesis. In particular, GPT-6.2 Astra proposed and developed the applications in Section~\ref{sec:consequences}. Mira Dot (an OpenAI assistant) provided extremely helpful research assistance and commentary. 

The choice of problem, high-level approach, and final written form are my own. I have done my best to check the proof and situate the result in the literature---but since simplicial topology is outside my primary areas of expertise, I have less confidence in my assessment than I usually would. Any errors or omissions remain my responsibility.

\enlargethispage{3\baselineskip}

\end{document}